\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
            urlcolor=blue!40!black]{hyperref}

\newcommand{\manuscripttitle}{Rational menus and optimal policies for Witsenhausen's counterexample}
\newcommand{\manuscriptkeywords}{Witsenhausen's counterexample, decentralized control, Gaussian estimation, quantization}
\hypersetup{
  pdftitle={\manuscripttitle},
  pdfauthor={Joseph M. Shunia},
  pdfsubject={Optimal strategies, cost bounds and finite signal alphabets in two-stage stochastic control},
  pdfkeywords={\manuscriptkeywords}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\clip}{clip}
\title{\vspace{-1.5\baselineskip}%
  Rational menus and optimal policies\\for Witsenhausen's counterexample}
\author{Joseph M. Shunia\thanks{Independent researcher, Ann Arbor, Michigan, United States.
  Email: \href{mailto:jshunia@gmail.com}{\texttt{jshunia@gmail.com}}.}}
\date{December 12, 2026}

\begin{document}
\maketitle
\vspace{-\baselineskip}

\begin{abstract}
We give an optimal pair of controls and the exact minimum cost in
Witsenhausen's scalar Gaussian problem for every positive effort weight
and every source variance. We approximate the first controller's signal
by offering a finite menu of rational levels and fees. Comparisons at
rational inputs select a sequence of signals whose almost sure limit,
paired with its posterior mean, attains the minimum. For a nondegenerate source, restricting the
signal to $N$ levels increases the optimal cost by order $N^{-2}$.
We also give a finite search with two-sided cost bounds. It approximates
the decoder by a series with bounded coefficients, so that one cost estimate
applies to every completion of a finite coefficient prefix.
\\[2mm]
\\[2mm]
Gaussian estimation, quantization.
\end{abstract}

\section{Introduction}

Suppose the first controller can send just two signals, $-4$ and $4$.
It sees a sample $x$ from $N(0,25)$ and pays $(t-x)^2/25$ to send $t$.
Sending the nearer signal costs, on average,
\[
 \frac{1}{25}\E\big[(|X|-4)^2\big]=\frac{41-40\sqrt{2/\pi}}{25}.
\]
The second controller sees the signal plus independent standard normal
noise. If it guesses the signal by the sign of its observation, its mean
squared error is $64\Phi(-4)$, where $\Phi$ is the standard normal
distribution function. The sum is less than $0.39$, using
$\Phi(-4)\le\phi(4)/4$ for the standard normal density $\phi$.
Every affine signal $sX/5+b$, even with the best decoder,
costs at least
\[
 (1-s/5)^2+\frac{s^2}{1+s^2}\ \ge\ \frac12 .
\]
Gaussian regression gives the second term. For $s\le1$ use the first
term for the bound, and for $s\ge1$ use the second.

This is the signaling effect in Witsenhausen's counterexample~\cite{wit}.
The first controller can improve the observation by moving the state
farther. How should it choose among more than two signals? How much does
it lose by using only finitely many?

Let $X\sim N(0,\sigma^2)$ and $Z\sim N(0,1)$ be independent. Write
$T(x)=x+u_1(x)$ for the state after the first action and $-d(y)=u_2(y)$
for the second action. The observation is $Y=T(X)+Z$. With $k>0$ set
\begin{equation}\label{cost}
 J(T,d)=\E\left[k(T(X)-X)^2+(T(X)-d(Y))^2\right],
 \qquad V=\inf_{T,d}J(T,d).
\end{equation}
Both functions range over real Borel maps, and infinite costs are allowed.
ProofAtlas Problem~422~\cite{atlas} asks for the two actions and the
exact minimum. We use its coefficient $k$ in front of the square. Thus
the example above has $k=1/25$, often written as $(0.2)^2$.

A \emph{menu} is a finite set $L\subset\Q^2$. A pair $(t,b)\in L$
offers the signal $t$ for the price $k(t-x)^2+b$ at input $x$.
Let $U_L(x)$ be the smallest signal among the cheapest offers, with
$U_\varnothing=0$. The fee $b$ changes the choice of signal and does
not enter~\eqref{cost}. For a signal rule $T$, let $m_T$ denote its
posterior mean given the observation, as in~\eqref{posterior} below.

\begin{theorem}\label{main}
Let $k,\sigma>0$. The following statements hold.
\begin{enumerate}
\item The minimum cost is
\begin{equation}\label{menuvalue}
 V=\inf_{L\subset\Q^2,\ L\ {\rm finite}} J(U_L,m_{U_L}).
\end{equation}
The rational comparisons in Section~\ref{cuts} specify menus $L_{i_n}$
for which $T_*(x)=\liminf_n U_{L_{i_n}}(x)$ is finite everywhere.
The optimal actions they give are
\[
 \boxed{\quad u_1(x)=T_*(x)-x,\qquad u_2(y)=-m_{T_*}(y).\quad}
\]
\item Let $V_N$ be the infimum in~\eqref{cost} when $T$ takes at most
$N$ values. There are $0<c\le C<\infty$, depending only on $k,\sigma$,
such that for every $N\ge1$,
\begin{equation}\label{rate}
 cN^{-2}\le V_N-V\le C N^{-2}.
\end{equation}
The upper bound holds even for rational menus of at most $N$ offers.
\item A finite calculation at level $n\ge0$ gives a rational $v_n$,
a rational menu with signal rule $T_n$, and a decoder $d_n$ satisfying
\begin{equation}\label{finite}
 |v_n-V|\le 2^{-n-4},\qquad 0\le J(T_n,d_n)-V\le 2^{-n-2}.
\end{equation}
The choices can be made so that $T_n$ converges off a countable set
and in every finite $L^p$ of the source, $1\le p<\infty$, and $d_n$
converges locally uniformly. The pointwise lower limit of the signals
and the limit decoder attain $V$.
\end{enumerate}
For $\sigma=0$ both actions zero give the minimum zero.
\end{theorem}

The comparisons in part~1 can involve infinitely many scores.
Part~3 uses rational enclosures of the parameters at finite precision.
Its stopping rule controls the cost. Convergence of the policies needs
no uniqueness assumption and has no prescribed rate in general. The Lean formalization~\cite{lean}
proves part~1 including the comparison with every Borel pair, the
zero-variance case, and an abstract selection lemma used in part~3.
The rate and the finite numerical bounds have written proofs below.

\paragraph{Earlier and concurrent work.}
Witsenhausen proved existence~\cite[Theorem~1]{wit}.
Wu and Verd\'u~\cite[Section~III and Theorems~1--2]{wv} reduced the
problem to transport and estimation and obtained an analytic left inverse
for an optimal encoder. Gnecco and Sanguineti~\cite{gs} studied
suboptimality bounds. Saldi, Y\"uksel and Linder~\cite[Theorem~12]{syl}
proved convergence of finite-model costs. Zhu~\cite[Propositions~3.5,
4.1 and 4.9]{zhu} studied the restriction to finitely supported laws,
proved convergence of the optimal values and described weighted
decision cells. A weak limit point of optimal finite laws is optimal.
Selecting one limiting policy requires a further choice. Lu and
Li~\cite[Theorem~1]{lu} determine the region of linear optimality.

At the parameters of our opening example, He~\cite{he,he2} gave
two-sided bounds and specified an attaining pair by selecting a weak
limit of grid laws. In concurrent work, Li and ChatGPT~\cite[Theorem~1.1]{li}
gave a construction for all positive parameters by approximating inverse
thresholds. Their draft and our original coefficient tables
both date from December 11, 2026. We make no claim of priority for
selecting an optimal pair. Our construction prices the signals by
their decoder risks. We quantify the gap in the finite-support
approximation by bounding the price reduction from moving a signal.
For the finite search we need no test of whether a proposed sequence
of decoder coefficients comes from a probability law.

\section{Selecting the signals by rational comparisons}\label{cuts}

We first allow $X$ to have any probability law $\mu$ on $\R$ with
finite second moment. The noise remains independent and standard
normal. Define
\begin{equation}\label{posterior}
 m_T(y)=\frac{\int T(x)\phi(y-T(x))\,d\mu(x)}
                 {\int \phi(y-T(x))\,d\mu(x)} .
\end{equation}
For the two equally likely signals in the introduction, the likelihood
ratio at $y$ is $e^{8y}$ in favor of $4$. Thus the best decoder for that
menu is $4\tanh(4y)$.

\begin{lemma}\label{bayes}
For every Borel $T$ the function $m_T$ is continuous and
$J(T,m_T)\le J(T,d)$ for every Borel $d$. If $T_j\to T$ almost surely,
then $m_{T_j}\to m_T$ locally uniformly and
\begin{equation}\label{fatou}
 J(T,m_T)\le\liminf_j J(T_j,m_{T_j}).
\end{equation}
\end{lemma}

\begin{proof}
On each compact set of $y$ the functions $|t|^a\phi(y-t)$ for
$a=0,1,2$ are bounded uniformly in $t\in\R$. The denominator
in~\eqref{posterior} is positive. For any $y_j\to y$, dominated
convergence gives $m_{T_j}(y_j)\to m_T(y)$. Taking $T_j=T$ gives
continuity. If uniform convergence failed on a compact interval, a
subsequence of points witnessing failure would have a convergent
subsequence there, a contradiction.

By Tonelli's theorem the second term of the cost is the integral in
$y$ of
\[
 \int (T(x)-d(y))^2\phi(y-T(x))\,d\mu(x).
\]
For each $y$ this is a finite quadratic in $d(y)$ with positive leading
coefficient and minimizer $m_T(y)$. Finally apply the convergence above
at $y_j=T_j(x)+z$ and use Fatou's lemma on the original pair $(X,Z)$.
\end{proof}

For a decoder $d$ write
\begin{equation}\label{price}
 R_d(t)=\E\big[(t-d(t+Z))^2\big],\qquad f_d(x,t)=k(t-x)^2+R_d(t).
\end{equation}
Then $J(T,d)=\E f_d(X,T(X))$. The point of the fee in a menu is that
$R_d(t)$ depends on the offered signal but is the same for every input.

\begin{lemma}\label{infimum}
Formula~\eqref{menuvalue} holds for every $\mu$ of finite second moment.
Every menu gives a nondecreasing Borel signal rule.
\end{lemma}

\begin{proof}
For $x<x'$ compare the two winning offers with the result of swapping
them. The fees cancel, leaving
$2k(x'-x)(U_L(x')-U_L(x))\ge0$. This proves monotonicity.

Denote the right side of~\eqref{menuvalue} by $v$. Feasibility gives
$V\le v\le k\E X^2$. Fix a bounded continuous decoder $d$.
Then $R_d$ is continuous by dominated convergence. On any finite
$D\subset\Q$ containing zero choose rational fees satisfying
$R_d(t)<b_t<R_d(t)+\epsilon$. For the resulting menu,
\[
 f_d(x,U_L(x))\le \min_{t\in D} f_d(x,t)+\epsilon.
\]
Replacing $d$ by the posterior mean for this menu can only improve
its expected cost. Let $\epsilon$ decrease to zero and let $D$ increase
to $\Q$. The minima decrease to the infimum over $\R$ and are bounded
by $kx^2+R_d(0)$. Thus $v\le J(T,d)$ for any Borel $T$.

Given any pair of finite cost, $T(X)$ is square integrable since
$k>0$. By Lemma~\ref{bayes}, so is $m_T(T(X)+Z)$. Clip $m_T$ to
$[-j,j]$ and apply the preceding bound. The clipped estimates
converge in $L^2$ at this observation, so $v\le J(T,m_T)\le J(T,d)$.
For an infinite cost the inequality is immediate.
\end{proof}

\subsection*{A prescribed sequence of menus}

Fix enumerations $(L_i)_{i\ge0}$ of all menus and $(q_j,r_j)_{j\ge0}$
of $\Q^2$. Repetitions are harmless. For instance, at stage $h=1,2,\ldots$
use the reduced fractions with numerator of absolute value at most $h$
and positive denominator at most $h$. List their pairs lexicographically
and all subsets of the list in binary order. The Lean proof uses the
natural-number decoders for these countable types~\cite{lean}.

Put $U_i=U_{L_i}$ and $c_i=J(U_i,m_{U_i})$. Start with $S_0=\{0,1,\ldots\}$.
At step $j$ let $A_j=\{i:U_i(q_j)\le r_j\}$ and put
\begin{equation}\label{cutrule}
 S_{j+1}=
 \begin{cases}
 S_j\cap A_j,& \inf_{i\in S_j\cap A_j}c_i=V,\\
 S_j\setminus A_j,&\text{otherwise}.
 \end{cases}
 \qquad
 i_n=\min\{i\in S_n:c_i<V+1/(n+1)\}.
\end{equation}
Use $+\infty$ for an empty infimum. The value in this test is the
countable infimum in~\eqref{menuvalue}. Since the infimum of a union
of two sets is the smaller infimum, every $S_j$ retains value $V$.
Hence $i_n$ exists, and each rational comparison eventually has a
constant answer along the chosen sequence.

\begin{proof}[Proof of Theorem~\ref{main}, part 1]
Suppose $\mu$ is atomless and gives positive mass to every open
interval, as does a nondegenerate Gaussian. Write $B_n=U_{i_n}$.
The effort bound gives
\[
 \E B_n(X)^2\le D:=2\E X^2+2(V+1)/k .
\]
Monotonicity gives, for each $x$,
\[
 -\sqrt{D/\Pr(X<x)}\le B_n(x)\le\sqrt{D/\Pr(X>x)}.
\]
Indeed a positive value at $x$ bounds all values to its right from
below, and a negative one bounds those to its left from above.

The lower limit $T_*$ is therefore finite and nondecreasing.
At rational $q$, a gap between the lower and upper limits of $B_n(q)$
would contain a rational $r$, contradicting the eventual decision
at $(q,r)$. Thus $B_n(q)\to T_*(q)$. For rational $q>x$,
$\limsup_n B_n(x)\le T_*(q)$. Let $q$ decrease to $x$ at each
continuity point of $T_*$. The exceptional set is countable, hence
$\mu$-null. Lemma~\ref{bayes} gives
\[
 V\le J(T_*,m_{T_*})\le\liminf_n c_{i_n}=V .\qedhere
\]
\end{proof}

\section{The cost of using only \texorpdfstring{$N$}{N} signals}\label{levels}

Return to $X\sim N(0,\sigma^2)$ with $\sigma>0$.
To compare $V_N$ with $V$, we need a curvature bound for
the price in~\eqref{price} that holds as the decoder varies.

\begin{lemma}\label{envelope}
If $\|T(X)\|_2\le A$, then $|m_T(y)|\le 2|y|+A$.
For any Borel decoder with $|d(y)|\le2|y|+A$, the risk $R_d$ is twice
continuously differentiable and
\begin{equation}\label{derivatives}
 |R'_d(t)|+|R''_d(t)|\le C_A(1+t^2)
\end{equation}
for a constant independent of $d$. Put
$H_d(x)=\min_t f_d(x,t)$. Every minimizing signal satisfies
\begin{equation}\label{growth}
 |t|\le2|x|+(2+A)/\sqrt k .
\end{equation}
The smallest minimizer is Borel and the minimizer is unique outside a
countable set of inputs.
\end{lemma}

\begin{proof}
Write $W=(T(X)-y)^2$ and $w(s)=e^{-s/2}$. For an independent copy
$W'$ we have $(W-W')(w(W)-w(W'))\le0$. Taking expectations shows
that $\E[Ww(W)]/\E w(W)\le\E W$. The left side is the posterior
second moment about $y$. Its square root bounds $|m_T(y)-y|$ and
is at most $|y|+A$.

Differentiate $\int(t-d(y))^2\phi(y-t)\,dy$ at fixed $y$.
With $z=y-t$ and $a=t-d(y)$, the two derivatives of the integrand are
\[
 (2a+za^2)\phi(z),\qquad
 \big(2+4za+(z^2-1)a^2\big)\phi(z).
\]
On compact $t$-intervals a polynomial times a Gaussian in $y$ dominates
both expressions. Now $|a|\le3|t|+2|z|+A$, which proves~\eqref{derivatives}.

Coercivity gives a nonempty compact set of minimizers. Testing $t=0$
gives $H_d(x)\le kx^2+(2+A)^2$, hence~\eqref{growth}. The same
interchange argument as in Lemma~\ref{infimum} orders every minimizer
at $x$ below or equal to every minimizer at $x'>x$. The smallest
selection is therefore nondecreasing. At a tie the open interval between
the extreme minimizers contains a rational. Such intervals are disjoint
for distinct inputs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}, part 2]
For any pair of cost at most $k\sigma^2+1$, we have
$\|T(X)\|_2\le A:=\sigma+\sqrt{\sigma^2+1/k}$. Replace the decoder by
$d=m_T$. For this fixed decoder the best first controller costs
$\E H_d(X)$ by Lemma~\ref{envelope}. Consequently
\begin{equation}\label{regret}
 J(T,d)-V\ \ge\ \E\big[f_d(X,T(X))-H_d(X)\big].
\end{equation}

\emph{Lower bound.}
On $|x|\le2\sigma$, $|t|\le 2A+1$, choose $D\ge1$ bounding both
$|\partial_t f_d|$ and $|\partial_t^2 f_d|$ uniformly in these decoders.
For $|t|\le2A$, moving from $t$ to $t-\partial_t f_d(x,t)/D$
stays in the larger interval. Taylor's inequality gives
\begin{equation}\label{gradient}
 f_d(x,t)-H_d(x)\ge
 \frac{|\partial_t f_d(x,t)|^2}{2D}
 =\frac{2k^2}{D}|x-a_d(t)|^2,\qquad
 a_d(t)=t+\frac{R'_d(t)}{2k}.
\end{equation}
Thus each signal can have small excess price only near one input.
The event $|X|\le2\sigma$, $|T(X)|\le2A$ has probability at least
$1/2$ by the two second-moment bounds. If $T$ uses at most $N$ signals,
remove from this event the inputs within $\sigma/(4N)$ of any of
the at most $N$ numbers $a_d(t)$. The removed probability is at most
$1/(2\sqrt{2\pi})<1/4$ by the Gaussian density bound. Integrating
\eqref{gradient} on what remains proves
$J(T,d)-V\ge k^2\sigma^2/(32DN^2)$. For pairs above the original cutoff
the gap already exceeds one, since $V\le k\sigma^2$.

\emph{Upper bound.}
Fix an optimal pair from part~1. With $d=m_{T_*}$,
$T_*(x)$ minimizes $f_d(x,\cdot)$ almost surely by~\eqref{regret},
so $\partial_t f_d(x,T_*(x))=0$ there.
Put $m=\lfloor(N+1)/2\rfloor$. Round the magnitude of $t$ toward
zero in the coordinate $|t|/(1+|t|)$, using mesh $1/m$. More explicitly,
\[
 j=\left\lfloor\frac{m|t|}{1+|t|}\right\rfloor,\qquad
 q(t)=\operatorname{sgn}(t)\frac{j}{m-j}.
\]
There are $2m-1\le N$ rational levels. Since the inverse coordinate
$u/(1-u)$ has derivative $(1-u)^{-2}$,
\[
 |q(t)|\le |t|,\qquad |q(t)-t|\le (1+|t|)^2/m .
\]
Taylor's theorem at $t=T_*(x)$ and~\eqref{derivatives} give
\[
 f_d(x,q(t))-f_d(x,t)\le C_{k,\sigma}(1+|t|)^6/m^2 .
\]
The right side is integrable by~\eqref{growth} and Gaussian moments.
For each of the rounded levels $s$ choose a rational fee between
$R_d(s)$ and $R_d(s)+m^{-2}$. The winning offer has true price at
most $f_d(x,q(t))+m^{-2}$. Integrate and replace $d$ by the menu's
posterior mean. Since $m\ge N/2$, this proves the asserted bound.
\end{proof}

In particular, no finite menu attains the value for positive variance.
The upper bound used the risk of an optimal decoder to price its levels.
We next construct menus with certified error using only the parameters.

\section{A cube of decoders}\label{cube}

A posterior mean is a ratio of two Gaussian integrals. Its numerator
and denominator are related by differentiation, so one sequence of
coefficients suffices. The useful feature of this representation is
that we can vary the coefficients independently.

For $c\in[-1,1]^{\{0,1,\ldots\}}$ put
\begin{equation}\label{series}
 A_c(y)=\sum_{j=0}^\infty c_j\frac{y^j}{\sqrt{j!}},\qquad
 \ell(y)=e^{-2\sigma|y|-2\sigma^2},\qquad B(y)=2|y|+2\sigma .
\end{equation}
Write $\clip_b$ for projection onto $[-b,b]$ and define
\begin{equation}\label{decoder}
 d_c(y)=\clip_{B(y)}
 \left(\frac{A'_c(y)}{\max\{A_c(y),\ell(y)\}}\right),
 \qquad F(c)=\E H_{d_c}(X).
\end{equation}

\begin{lemma}\label{cubemin}
The function $F$ is continuous in the product topology and
$\min_c F(c)=V$. Every optimal pair agrees almost surely with
$d_c$ and its smallest minimizing signal rule for some minimizing $c$.
\end{lemma}

\begin{proof}
Suppose $J(T,d)\le k\sigma^2$. Writing $U=T(X)$ gives
$\|U\|_2\le2\sigma$. Set
\[
 c_j=\E\left[e^{-U^2/2}\frac{U^j}{\sqrt{j!}}\right].
\]
The absolute value of the integrand is at most one since
$U^{2j}/j!\le e^{U^2}$. The absolute majorants of the series and its
derivatives converge uniformly on compact intervals. Termwise integration
and differentiation give
\[
 A_c(y)=\E e^{yU-U^2/2},\qquad
 A'_c(y)=\E[U e^{yU-U^2/2}].
\]
Thus $A'_c(y)/A_c(y)$ is $m_T(y)$. Jensen's inequality gives
$A_c(y)\ge \exp(y\E U-\E U^2/2)\ge\ell(y)$.
Lemma~\ref{envelope} gives $|m_T(y)|\le B(y)$. Thus neither the
denominator bound nor the projection changes this posterior mean.

For any other $c$, formula~\eqref{decoder} still gives a continuous
decoder with the same growth bound. In particular $F(c)$ is the
cost of an admissible pair by Lemma~\ref{envelope}. Conversely an
optimal pair can first replace its decoder by its posterior mean and
then minimize the price pointwise. Neither replacement raises the cost.
The strict quadratic minimum in Lemma~\ref{bayes} forces equality
of the decoders almost everywhere for the observation law. This law
has everywhere positive density. Equality of the first rules holds
almost surely for the source by the countable tie set.

Finally, coordinatewise convergence gives locally uniform convergence
of $A_c,A'_c$ and $d_c$. It also gives locally uniform convergence of
$R_{d_c}$ by truncating $Z$ and using
$|t-d_c(t+Z)|\le3|t|+2|Z|+2\sigma$ on the tails.
For fixed $x$ all minimizers lie in the same compact interval
by~\eqref{growth}. Hence the minima converge. The bound
$H_{d_c}(x)\le kx^2+4(1+\sigma)^2$ proves continuity of $F$ by
dominated convergence.
\end{proof}

\section{Prices from finitely many coefficients}\label{calculation}

We give the scales explicitly so that the lower bound on $V$ can be
computed without any information about an optimizer. There is considerable
slack in them. Choose an integer
\[
 b\ge\max\{2,\sigma,k,2(1+\sigma)/\sqrt k\}.
\]
At level $n\ge0$ put
\begin{equation}\label{scales}
 \begin{gathered}
 m=n+10b+20,\quad h=2^{-m},\quad r=\lceil4\sqrt m\rceil,\quad
 L=4br,\\
 M=2^{8L^2},\qquad D=64L^2,\qquad \delta=2^{-D},
 \qquad \epsilon_n=2^{-n-4}.
 \end{gathered}
\end{equation}
Here $L$ bounds the observations retained in the calculation.

Write $c_j=-1+2\sum_{p\ge1}\omega_{jp}2^{-p}$ with bits
$\omega_{jp}\in\{0,1\}$. Either expansion is allowed at a dyadic
boundary. Order the bits by increasing $(\max(j,p),j,p)$
lexicographically. A word $Q$ at level $n$ specifies the bits
$0\le j\le D$, $1\le p\le D$. These words are prefixes in the given
order. Write $a=a(Q)$ for the midpoints of the specified coefficient
intervals, each of length $2\delta$, with all further coefficients zero.
Thus $A_a$ is a polynomial. A completion of $Q$ is any $c$ having
an expansion beginning with $Q$.

\subsection*{The finite calculation}

Divide $[-r,r]$ into cells of length $\delta$ with midpoints $z_i$
and standard normal masses $p_i$. Use this grid for both the noise
$Z$ and the standardized source $X/\sigma$. Let
$\mathcal D=\delta\mathbb Z\cap[-3br,3br]$. For each $t\in\mathcal D$
compute a rational fee $\beta_Q(t)$ within $h$ of
\begin{equation}\label{fees}
 \sum_i p_i\big(t-d_a(t+z_i)\big)^2 .
\end{equation}
Let $T_Q$ be the signal rule for the menu of all $(t,\beta_Q(t))$ and
let $P_Q(x)$ be its winning price. Compute $q_n(Q)$ within $h$ of
\begin{equation}\label{score}
 \sum_i p_i P_Q(\sigma z_i),\qquad
 P_Q(x)=\min_{t\in\mathcal D}\{k(t-x)^2+\beta_Q(t)\}.
\end{equation}
The masses in both sums retain their original normalization.

These are finite operations on approximations to $k,\sigma$. Given
convergent rational enclosures, first choose $b$ using strict upper
bounds and a positive lower bound on $k$. Evaluate each sum by rational
interval arithmetic, doubling precision until its width is below $h$,
and use the midpoint. Enclose minima and maxima by applying the operation
to the lower and upper endpoints separately. Thus even a tie requires
no equality test on real parameters. Denominators in~\eqref{decoder}
are bounded away from zero on the grid. To compute Gaussian masses,
integrate the exponential series on each cell. On an argument interval
of magnitude at most $A$, once the first omitted index exceeds $2A$,
twice its term at $A$ bounds the absolute remainder. The integrated
bound gains a factor equal to the cell length. Square roots can be
enclosed by bisection and $\pi$ by the alternating arctangent series
in Machin's formula. These prescriptions terminate at every fixed level.

\begin{proposition}\label{uniform}
For every completion $c$ of $Q$,
\begin{equation}\label{enclose}
 |q_n(Q)-F(c)|\le\epsilon_n,\qquad
 |q_n(Q)-J(T_Q,d_c)|\le\epsilon_n.
\end{equation}
In particular these estimates hold for $c=a(Q)$. For $|x|\le\sigma r$,
\begin{equation}\label{near}
 0\le f_{d_c}(x,T_Q(x))-H_{d_c}(x)\le6h.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Series estimates.}
On $[-L,L]$ the absolute majorants for $A_c,A'_c,A''_c$ are at most
\[
 \sum_{j\ge0}\frac{(2L)^j}{\sqrt{j!}}
 \le\sqrt2\,e^{4L^2}\le M .
\]
Use $j,j(j-1)\le2^j$, $L\ge1$ and Cauchy--Schwarz with one factor
$2^{-j/2}$. For $j>D$, the bound $j!\ge(j/e)^j$ gives
$L^j/\sqrt{j!}\le4^{-j}$ and $j4^{-j}\le2^{-j}$. The tails for
the function and first derivative are therefore at most $\delta$.
Rounding the remaining coefficients adds at most $M\delta$ to each.

The denominator in~\eqref{decoder} is at least $e^{-4L^2}\ge M^{-1}$
and is $M$-Lipschitz on this interval. For two such ratios the change
is bounded by $M$ times the numerator change plus $M^3$ times the
denominator change. Projection adds at most $2|y-y'|$ when the interval
of projection moves. Consequently
\begin{equation}\label{lip}
 \operatorname{Lip}_{[-L,L]} d_c\le M^5,\qquad
 \sup_{|y|\le L}|d_c(y)-d_a(y)|\le M^5\delta .
\end{equation}
Indeed the first bound uses $M^2+M^4+2\le M^5$, and the second uses
$2M(M+M^3)\le M^5$.

\emph{Comparison with grid prices.}
Take $|x|\le\sigma r$, $|t|\le3br$, $|z|\le r$. Round $t$ to any
$t'\in\mathcal D$ within $\delta$ and $z$ to its cell midpoint.
All observation arguments have absolute value at most $L$ and both
decoder values have magnitude at most $4L$. The change of the squared
residual, including replacement of $c$ by $a$, is at most
$10L(\delta+3M^5\delta)$ by~\eqref{lip}. The effort term changes by
at most $8L^3\delta$, even if $x/\sigma$ is also replaced by its cell
midpoint. Together these errors are at most
\[
 50 L^3 M^5\delta=50 L^3 2^{-24L^2}\le h,
\]
since $L^2\ge m$ and $L\ge2$.

The omitted noise contributes at most
\[
 \E\big[(5L+2|Z|)^2\mathbf1_{\{|Z|>r\}}\big]
 \le\sqrt2(5L+2\sqrt[4]{3})^2e^{-r^2/4}
 \le100L^2 e^{-r^2/4}.
\]
Here we used Cauchy--Schwarz, $\E Z^4=3$ and
$\Pr(|Z|>r)\le2e^{-r^2/2}$. Similarly the contribution of
$kX^2+4(1+\sigma)^2$ on $|X|>\sigma r$ is at most
$40 b^3 e^{-r^2/4}$. Each bound is at most $h$.
Indeed $m\ge40$, $L\le20b\sqrt m\le2m^{3/2}$, and
$1600m^{9/2}e^{-4m}\le2^{-m}$ at $m=40$ with decreasing ratio thereafter.

Adding the error in~\eqref{fees} proves
\begin{equation}\label{round}
 |f_{d_c}(x,t)-k(t'-x)^2-\beta_Q(t')|\le3h .
\end{equation}
In particular $|R_{d_c}(t')-\beta_Q(t')|\le3h$ at every grid point.
This last estimate is independent of $x$.

\emph{Taking minima.}
On $|x|\le\sigma r$ a true minimizing signal has magnitude at most
$2\sigma r+2(1+\sigma)/\sqrt k\le3br$ by~\eqref{growth}.
Round such a minimizer in~\eqref{round} to obtain $P_Q(x)\le H_{d_c}(x)+3h$.
Conversely the actual signal $T_Q(x)$ has true price within $3h$
of $P_Q(x)$ and at least $H_{d_c}(x)$. This gives~\eqref{near} and
bounds both the minimum and the chosen price within $3h$ of $P_Q(x)$.

Replacing $x/\sigma$ by its midpoint changes $P_Q(x)$ by at most $h$
by the effort estimate, uniformly over the offers. Off the source grid
the offer at zero and the fee estimate give
\[
 H_{d_c}(x)\le f_{d_c}(x,T_Q(x))
 \le kx^2+4(1+\sigma)^2+6h .
\]
Thus the omitted source contribution is at most $7h$. Including the
last rounding in~\eqref{score}, the total error is at most
$3h+h+7h+h=12h\le\epsilon_n$ in both estimates.
\end{proof}

\section{Keeping one sequence of near minimizers}\label{select}

A new minimization at each precision could alternate between two
different optimal policies. We retain the earlier comparisons.
Let $v_n=\min_Q q_n(Q)$ and keep a word $Q$ at level $n$ precisely when
\begin{equation}\label{survive}
 q_i(Q|_i)\le v_i+2\epsilon_i\qquad (0\le i\le n),
\end{equation}
where $Q|_i$ denotes its level-$i$ prefix. Choose the lexicographically
first remaining word $Q_n$, with zero before one. Set
$T_n=T_{Q_n}$ and $d_n=d_{a(Q_n)}$.

\begin{proof}[Proof of Theorem~\ref{main}, part 3]
Apply Proposition~\ref{uniform} first to a word containing a minimizer
of $F$ and then to a word of least score. This gives
$|v_n-V|\le\epsilon_n$. Every expansion of every minimizing coefficient
sequence passes all the tests, so $Q_n$ exists. For any surviving $Q$
and any completion $c$,
\[
 V\le F(c)\le J(T_Q,d_c)\le q_n(Q)+\epsilon_n
 \le v_n+3\epsilon_n\le V+4\epsilon_n.
\]
This proves~\eqref{finite} and gives the absolutely convergent series
$V=v_0+\sum_{n\ge0}(v_{n+1}-v_n)$.

The level-$n$ prefix of $Q_{n+1}$ passed every level through $n$.
It is therefore at least $Q_n$ in lexicographic order. At any fixed
level the prefixes are nondecreasing in a finite ordered set and must
stabilize. The stable prefixes determine an infinite array and hence
a sequence $c^*$ with $a(Q_n)\to c^*$ coordinatewise. This is the
selection argument formalized in~\cite{lean}. Lemma~\ref{cubemin}
gives $F(c^*)=V$ and locally uniform convergence $d_n\to d_{c^*}$.

The offer at zero bounds the selected signals everywhere by
\[
 |T_n(x)|\le 2|x|+\frac{2(1+\sigma)+\sqrt{6h}}{\sqrt k}.
\]
For fixed $x$, eventually $|x|\le\sigma r$. By~\eqref{near} and
locally uniform convergence of the risks, every limit point of
$T_n(x)$ minimizes $f_{d_{c^*}}(x,\cdot)$. In particular the finite
lower limit does. By Lemma~\ref{envelope} there is convergence except
at a countable set. The common growth bound and Gaussian moments give
the $L^p$ assertions. Averaging the limiting minimum gives
$F(c^*)=V$. Finally, for zero source variance the two zero actions
give cost zero, which is optimal by nonnegativity.
\end{proof}

The same argument describes all optimal pairs up to null sets. Take
the successive prefixes of any infinite array passing~\eqref{survive}
at every level. Its cost under $F$ is within $4\epsilon_n$ of $V$
for every $n$, hence equals $V$. Conversely every optimal pair is
represented in this way by Lemma~\ref{cubemin}. The array selected
above is the first such infinite array. Indeed at every fixed depth
its prefix precedes or equals that of any infinite survivor.

For fixed $k,\sigma$ there are $2^{D(D+1)}=2^{O_{k,\sigma}((n+1)^2)}$
words at level $n$ and $2^{O_{k,\sigma}(n+1)}$ entries in each
one-dimensional grid. The construction gives a stopping rule for
cost even when the first surviving prefixes take much longer to settle.

\section{When the cost controls the signal}\label{example}

For one choice of parameters the cost bound also gives a rate of
convergence to a particular signal. This example lies in the linear
region of Lu and Li~\cite{lu}. We give a direct estimate against
arbitrary competing rules.

\begin{proposition}\label{exampleprop}
Let $k=4$ and $\sigma=17/16$. The optimal signal and decoder are
$T_0^{\rm lin}(x)=16x/17$ and $d_0^{\rm lin}(y)=y/2$, up to null sets.
For every pair of finite cost,
\begin{equation}\label{stability}
 J(T,d)\ge\frac{33}{64}+
 \left(\frac{17}{4}-(1+1/\sqrt2)^2\right)
 \E\big[(T(X)-16X/17)^2\big] .
\end{equation}
\end{proposition}

\begin{proof}
Write $A=16X/17$, a standard normal variable, and
$\Delta=T(X)-A$. At the stated pair the effort costs $1/64$ and the
residual $(A-Z)/2$ costs $1/2$. Keeping the decoder $y/2$ and
completing the square gives
\[
 J(T,d_0^{\rm lin})=\frac{33}{64}+\frac{17}{4}\E\Delta^2.
\]
The most one can save by changing the decoder is
$\|\E[T(X)-Y/2\mid Y]\|_2^2$ by orthogonal projection.

Let $P$ and $P_0$ denote the laws of $(X,Y)$ for signals $T(X)$
and $A$, respectively. Conditional on $X$ the observation distributions
are unit Gaussians with means differing by $\Delta$. Integrating the
logarithm of their likelihood ratio gives
$\E_P\log(dP/dP_0)=\E\Delta^2/2$.
Under $P_0$, $A-Y/2$ is independent of $Y$ and has law $N(0,1/2)$.
Thus for bounded Borel $g$,
\[
 H=2g(Y)(A-Y/2)-g(Y)^2
 \quad\text{satisfies}\quad \E_{P_0}e^H=1.
\]
Jensen's inequality applied to $e^H dP_0/dP$ under $P$ gives
$\E_P H\le\E\Delta^2/2$. Take $g(Y)$ to be successively larger
symmetric truncations of $\E_P[A-Y/2\mid Y]$. The truncations converge
in $L^2$, bounding the squared norm of this conditional mean by
$\E\Delta^2/2$. Adding the conditional mean of $\Delta$ now gives
\[
 \|\E_P[T(X)-Y/2\mid Y]\|_2\le(1+1/\sqrt2)\|\Delta\|_2 .
\]
This proves~\eqref{stability}. Its positive coefficient forces the
optimal signal, and the posterior mean forces the decoder.
\end{proof}

In particular, at these parameters the menus from Section~\ref{select}
satisfy
\[
 \|T_n(X)-16X/17\|_2
 \le \frac{2^{-n/2-1}}{\sqrt{17/4-(1+1/\sqrt2)^2}} .
\]
The general selection argument needs no such stability inequality.

\section*{AI Assistance Disclosure}

OpenAI's GPT-6.2 Astra was used in an autoresearch loop and reported this discovery to the author.

\end{document}